\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,booktabs,microtype,needspace,tikz}
\usepackage[hidelinks,pdfauthor={Damian Reda},
  pdftitle={Infinitude and sharp concentration of primitive weird numbers}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\numberwithin{equation}{section}

\newcommand{\og}[1]{\href{https://github.com/damred/erdos-470-ii/tree/1412fa1acc0e29f56ecf7f69246d05976f561bd3}{#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dist}[1]{\left\|#1\right\|_{\R/\Z}}
\newcommand{\negli}{\mathcal E}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Lip}{Lip}
\newcommand{\ssec}[1]{\textsection\ref{#1}}
\newcommand{\tent}{\mathcal T}
\newcommand{\dx}[2]{P(#1)-P(#1-#2)}
\title[Concentration of primitive weird numbers]{Infinitude and sharp concentration\\ of primitive weird numbers}
\author[]{Damian Reda}
\date{29 December 2026}

\begin{document}
\begin{abstract}
For all large $k$ we find $\gg 2^k/k$ prime pairs $2<p<q$ with $2^kpq$ primitive weird. This answers Erd\H os 470(ii) and proves Melfi's first conjecture. Let $P(x)$ count such integers up to $x$ over $k\ge1$. Then $P(x)\asymp x^{1/3}/\log x$, and $(x-x^\theta,x]$ captures a positive fraction of $P(x)$ for arbitrarily large $x$ exactly when $\theta>7/9$. At equality the count is $O(x^{1/3}/(\log x)^2)$. For $\theta\ge5/9$ the largest count over $X/16\le x\le X$ is $X^{\min(\theta-4/9,1/3)+o(1)}$. Consecutive primitive weird numbers have arbitrarily small relative gaps, proving Melfi's second conjecture. We use restrictions on divisor sums and prove a local mean-square estimate for primes near each large power of two.
\end{abstract}
\maketitle

\section{How tightly can primitive weird numbers cluster?}\label{intro}
The proper divisors of $70$ sum to $74$. To make $70$ one would have to leave out $4$, yet the only divisors small enough are $1$ and $2$. An integer whose proper positive divisors sum to more than the integer but have no subset summing to it is \emph{weird}. It is \emph{primitive weird} if none of its proper divisors is weird. Benkoski and Erd\H os \cite{BE} suggested there are infinitely many such numbers \href{https://www.erdosproblems.com/470}{(problem 470(ii))}.

We vary the factors of $70=2\cdot5\cdot7$. For $k\ge1$ put
\[
 \mathcal A_k=\{2^kpq:\ 2<p<q\text{ primes},\ 2^kpq\text{ primitive weird}\},
 \qquad W(k)=|\mathcal A_k|.
\]
Let $P(x)$ count the members of $\mathcal A=\bigcup_{k\ge1}\mathcal A_k$ up to $x$. Unique factorization makes the union disjoint and $W(k)$ a count of pairs. All logarithms are natural.

\begin{theorem}[Infinitude and counting]\label{main}
For every sufficiently large integer $k$,
\[
 W(k)\gg 2^k/k .
\]
For all sufficiently large real $x$,
\[
 P(x)\asymp x^{1/3}/\log x .
\]
\end{theorem}

Every sufficiently large exponent occurs. This answers Erd\H os 470(ii) and proves Melfi's Conjecture~1 \cite[p.~512]{M}. The proof gives no explicit threshold. Our main question is how short an interval can contain a positive fraction of $P(x)$.

\subsection*{Finding the primes}
Following Pickett \cite[\S 2]{grp}, we move two windows so that any prime in one works with any prime in the other. An estimate for almost all centres could miss every power of two. We average locally at \emph{each} prescribed centre.

\begin{theorem}[Local mean square for primes near powers of two]\label{local-ms}
For each positive integer $k$ set $X=2^{k+2}$ and
\begin{equation}\label{scale}
 n_0=\left\lfloor(k/3)^{1/10}\right\rfloor,\qquad
 h=2^{\lfloor k/3\rfloor+n_0},\qquad D=X/h .
\end{equation}
Let $\mathcal W$ consist of the integer starts $w$ with $[w,w+h)\subset [X-D,X+D)$, and let $\pi_h(w)$ count primes in $[w,w+h)$. Then
\[
 \frac{1}{|\mathcal W|}\sum_{w\in\mathcal W}
 \left(\frac{\pi_h(w)}{h/\log X}-1\right)^2
 \longrightarrow 0 \qquad (k\to\infty).
\]
\end{theorem}

For each fixed $\eta>0$ only $o(D)$ windows have relative error at least $\eta$, since each contributes at least $\eta^2$ to the sum. Here $h/X^{1/3}\to\infty$ but $h=o(X^{1/3+\delta})$ for every fixed $\delta>0$. Estimates for a fixed $\delta$ need not reach this length (see \ssec{related}).

\subsection*{The critical interval}
Put $T=2^k$ and $X_k=16T^3$. At each length $h$ in \ssec{windows}, the primes lie on opposite sides of $4T$ at distances $\asymp D$, yet $p+q=8T+O(h)$. Thus
\begin{align*}
 16T^3-Tpq &= 4T^2(8T-p-q)+T(4T-p)(q-4T)\\
           &= O(T^2h+TD^2).
\end{align*}
Since $D=4T/h$, the two terms balance at $h\asymp T^{1/3}$, giving the scale $T^{7/3}=(T^3)^{7/9}$. We construct clusters just above it and prove that equality is impossible for a positive fraction of the family.

\begin{theorem}[Sharp concentration threshold]\label{critical}
Write $\Delta_\theta(x)=P(x)-P(x-x^\theta)$ for $x>1$. For each fixed $\varepsilon>0$ and all sufficiently large $k$,
\begin{equation}\label{above}
 \Delta_{7/9+\varepsilon}(X_k)
 \gg_\varepsilon X_k^{1/3}/\log X_k .
\end{equation}
For every sufficiently large real $x$,
\begin{equation}\label{edge}
 \Delta_{7/9}(x)\ll x^{1/3}/(\log x)^2 .
\end{equation}
Consequently $\limsup_{x\to\infty}\Delta_\theta(x)/P(x)>0$ holds exactly for $\theta>7/9$.
\end{theorem}

The extra logarithm in \eqref{edge} decides equality. To study shorter intervals we vary the right endpoint by a factor of $16$, since successive $X_k$ differ by a factor of $8$.

\begin{theorem}[Concentration profile]\label{profile}
Uniformly for $0\le H\le x^{7/9}$ and all sufficiently large $x$,
\begin{equation}\label{latticebound}
 \dx{x}{H}\ll x^{1/9}+H x^{-4/9}.
\end{equation}
Put $F_\theta(X)=\max_{X/16\le x\le X}\Delta_\theta(x)$. Then
\begin{equation}\label{maxprofile}
 F_\theta(X)=X^{\min(\theta-4/9,\,1/3)+o(1)}
 \qquad (X\to\infty)
\end{equation}
uniformly for $\theta\ge5/9$.
\end{theorem}

For example, the maximum at $\theta=2/3$ is $X^{2/9+o(1)}$ (Figure~\ref{fig:profile}). The exact logarithmic order at $7/9$ and the profile below $5/9$ remain undetermined here.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.96cm,y=.81cm,font=\small]
 \draw[->] (0,0)--(4.44,0) node[right] {$\theta$};
 \draw[->] (0,0)--(0,3.8) node[above right] {$\displaystyle\lim_{X\to\infty}\frac{\log F_\theta(X)}{\log X}$};
 \foreach \x/\lab in {0/{5/9},1/{2/3},2/{7/9},3/{8/9},4/{1}}{
   \draw (\x,0.07)--(\x,-.07) node[below] {$\lab$};}
 \foreach \y/\lab in {1/{1/9},2/{2/9},3/{1/3}}{
   \draw (0.03,\y)--(-.03,\y) node[left] {$\lab$};}
 \draw[densely dotted] (0,2)--(1,2)--(1,0) (0,3)--(2,3)--(2,0);
 \draw[very thick] (0,1)--(2,3)--(4.15,3);
 \foreach \x/\y in {0/1,1/2,2/3}{\fill (\x,\y) circle (1.55pt);}
 \node[below right] at (1.03,1.92) {$\theta-4/9$};
\end{tikzpicture}
\caption{The exponent reaches $1/3$ at $7/9$. Only $\theta>7/9$ permits a positive fraction of $P(x)$.}
\label{fig:profile}
\end{figure}

\begin{corollary}[Oscillation and consecutive gaps]\label{gaps}
The function $P(x)\log x/x^{1/3}$ has no limit. Let $w_1<w_2<\cdots$ list \emph{all} primitive weird numbers. As conjectured by Melfi \cite[Conjecture~2, p.~513]{M},
\[
 \liminf_{i\to\infty}\frac{w_{i+1}-w_i}{w_i}=0 .
\]
\end{corollary}

\subsection*{Prior work and contribution}
Melfi \cite{M} obtained infinitude under a prime-gap hypothesis. Iannucci \cite{I} tabulated the family through $k=14$. Pickett \cite{grp} and \texttt{Hiphex} \cite{hip} both state the pair bound in Theorem~\ref{main}. Pickett \cite{ratios} also gives the order of $P(x)$. The construction of \texttt{Hiphex} \cite{hipclusters} implies \eqref{above} and controls the excess of the divisor sum as well.

We prove upper bounds \eqref{edge} and \eqref{latticebound} for \emph{every} cluster in $\mathcal A$. Combined with \eqref{above} and the global count, they settle the endpoint and give the profile down to $\theta=5/9$. The key is a restriction on the ratio $q/p$. Put $S=2^{k+1}-1$ and let $E$ be the excess of the proper divisor sum over $2^kpq$. As we show in \ssec{rows}, the remainders $(E-iq)\bmod p$ for $0\le i\le J=\lfloor E/q\rfloor$ must lie in $(S,p)$. Otherwise some proper divisors would sum to $E$ and the rest to $2^kpq$. Since $p<2S$, these remainders lie in less than half a period. Their successive differences are congruent modulo $p$ and so equal. For $J\ge1$ this gives
\[
                        J\,|q-\ell p|<p-S
\]
for some integer $\ell$. A long progression forces $q$ close to a multiple of $p$.

Consider $x\asymp S^3$. For \eqref{edge}, the remainders and the product constraint confine $p$ to a bounded number of intervals of length $O(S^{2/3})$. At fixed $p$ the product leaves an interval of length $O(S^{1/3})$ for $q$. Sieving twice gives
\[
       O\left(\frac{S^{2/3}}{\log S}\cdot\frac{S^{1/3}}{\log S}\right)
                 =O\left(\frac{S}{(\log S)^2}\right).
\]
The second logarithm rules out a positive fraction. Section~\ref{endpoint} treats all exponents.

For \eqref{latticebound} the second interval can be too short to sieve. We count instead on lines $\ell p+q=a$. The identity $a^2-4\ell pq=(q-\ell p)^2$ limits the number of lines near $q=\ell p$. Farther away, the product changes rapidly along each line.

\subsection*{Reading the proof}
For Erd\H os 470(ii), take Theorem~\ref{local-ms} and read \S\S\ref{gap}--\ref{windows} through the count at one length. The upper bounds in \S\S\ref{rows}--\ref{global} use elementary counting, sieves and exponential sums. They are independent of the construction and of Part~\ref{analytic-part}. Section~\ref{deductions} combines them with \eqref{above}.

Part~\ref{analytic-part} proves both prime estimates used in \ssec{windows}. It uses only Lemma~\ref{rough} from Part~\ref{counting-part}. Its analytic inputs are the ordinary and twisted prime sums \eqref{plain}--\eqref{twist}, obtained from nonvanishing of Dirichlet $L$-functions for $\Re s>1/2$ ($s\ne1$ for the principal character) \cite{grh,community}. See \hyperref[formal]{Formal verification} for a comparison with Lean.

\clearpage
\part{Construction and concentration}\label{counting-part}
\section{A gap in the sums of divisors}\label{gap}
Write $\sigma(N)=\sum_{d\mid N}d$. Fix $k\ge1$ and put $T=2^k$, $S=2T-1$. For odd primes $S+1<p<q$ write $N=Tpq$. Since $\sigma(N)=S(1+p)(1+q)$, the sum of the proper divisors is $N+E$, where
\[
  E=\sigma(N)-2N=S(p+q+1)-pq.
\]
As in the example of $70$, taking complements replaces the target $N$ by $E$ \cite[Lemma~2]{M}. We use a two-prime form of the criterion of Amato, Hasler, Melfi and Parton \cite[Theorem~3.1]{A}, as in \cite[\S 1]{grp}.

\begin{lemma}[Gap criterion]\label{gap-criterion}
It suffices to find an integer $C\ge0$ for which
\begin{equation}\label{eqgap}
                 Cq+S < E < (C+1)p .
\end{equation}
\end{lemma}

\begin{proof}
The left inequality gives $E>0$. Since $E=S(p+1)-q(p-S)<S(p+1)<pq$, no multiple of $pq$ can enter a sum for $E$. Grouping the remaining divisors according to whether they contain $p$, $q$ or neither gives sums of the form
\[
                    r p+s q+t,\qquad r,s\ge0,\quad 0\le t\le S,
\]
with integral coefficients. If $r+s\le C$ the sum is at most $Cq+S$. Otherwise it is at least $(C+1)p$. This proves weirdness.

To prove primitivity it suffices to check $N/\ell$ for each prime $\ell\mid N$, since $\sigma(d)/d$ is nondecreasing under divisibility. When $\ell^a$ exactly divides $N$, removing one factor $\ell$ multiplies the ratio by $1-1/\sigma(\ell^a)$. The largest remaining ratio occurs for $\ell=q$, as $q+1>p+1>S$. Even $N/q$ is deficient, since $\sigma(2^kp)-2^{k+1}p=S-p<0$.
\end{proof}

\subsection*{A gap beyond the first one}
Take $k=8$, $p=977$ and $q=1069$. Then $S=511$ and $E=1604$. The case $C=1$ of \eqref{eqgap} gives $1580<1604<1954$. Thus $267\,369\,728$ is primitive weird. See Figure~\ref{fig:gap}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.0047cm,y=1cm,font=\small]
 \draw[thin] (0,0)--(2430,0);
 \foreach \a/\b in {0/511,977/1580,1954/2430}{
   \draw[line width=2.4pt] (\a,0)--(\b,0);}
 \foreach \a in {0,511,977,1580,1954}{
   \draw (\a,-.09)--(\a,.09);
   \node[below,inner sep=3pt] at (\a,-.07) {$\a$};}
 \node[above] at (255,.12) {$r+s=0$};
 \node[above] at (1210,.12) {$r+s=1$};
 \node[above] at (2215,.12) {$r+s=2$};
 \draw[thin] (1604,0)--(1604,.46)--(1670,.63);
 \filldraw[fill=white,draw=black,thick] (1604,0) circle (1.8pt);
 \node[above,inner sep=1pt] at (1680,.66) {$E=1604$};
\end{tikzpicture}
\caption{Bounds on sums for each coefficient total. The rightmost band is truncated.}
\label{fig:gap}
\end{figure}

\subsection*{How to move the gap}
Write $p=2S-a$, $q=2S+b$ with $a,b>0$. Then $E-S=S(a-b)+ab$. Moving either prime by two changes $S(a-b)$ by $2S$, enough to jump over a gap. Since $q=2S+b$, taking $C=(a-b)/2+j$ cancels $S(a-b)$ in $E-S-Cq$ and leaves $j$ free. Both offsets are odd, so integral $j$ gives integral $C$. The margins in \eqref{eqgap} become
\begin{align}
 2(E-Cq-S)&=b(a+b-2j)-4jS,\label{mar1}\\
 2((C+1)p-E)&=2S-\{a(a+b+2j+2)-4jS\}.\label{mar2}
\end{align}
The example has $a=45$, $b=47$ and $j=2$. For large $k$ we will arrange that the two quadratic products nearly cancel $4jS$ at the same time.

\section{Many chances to choose two primes}\label{windows}
Pickett \cite[\S 2]{grp} moves the two centres continuously. We choose integer centres by balancing the terms in \eqref{mar1}, then shift the windows one integer at a time. This gives enough distinct starts to avoid the exceptions in Theorem~\ref{local-ms}.

Write $X=2(S+1)=4T$ for the centre of the prime windows. The products will lie near $X_k=16T^3$. For the moment fix a single length, with
\begin{equation}\label{range}
 n_0\le n\le k/1000,\qquad
 h=2^{\lfloor k/3\rfloor+n},\qquad D=X/h,\qquad I=[X-D,X+D),
\end{equation}
where $n$ is an integer and $n_0$ is as in \eqref{scale}. For each $n$ let $\mathcal W$ be the set of integer starts $w$ with $[w,w+h)\subset I$.

\subsection*{Why these scales?}
At offsets of size $D$, moving a prime by $h$ changes either product in \eqref{mar1}--\eqref{mar2} by order $Dh$. The available margin is of order $X$, suggesting $Dh=X$. Balancing the products against $4jS$ requires $j$ of order $D^2/X=D/h$. We want many such $j$, each small compared with $h$. Thus we need $h=o(D)$ and $D=o(h^2)$, forcing $h^3/X\to\infty$. Both requirements hold uniformly in \eqref{range}.

\subsection*{Choosing the centres}
Take $c=2^{-12}$ and let $j$ run through the integers in $[cD/h,2cD/h)$. Set
\[
 z=\left\lfloor\sqrt{2jS+j^2}\right\rfloor,\qquad
 P_j=2S+j-z,\qquad Q_j=2S+j+z .
\]
Indeed, at $a=z-j$, $b=z+j$ the first product is $2(z^2-j^2)$ and the second differs from it by just $2(z-j)$. Our choice of $z$ puts both within $O(z)$ of $4jS$. Uniformly in $j$, we have $j=o(h)$ and
$\sqrt c-o(1)\le z/D\le\sqrt{2c}+o(1)$.
For each integer $0\le i<h$ pair the intervals
\begin{equation}\label{pairs}
 [P_j+1-i-5h,\, P_j+1-i-4h),\qquad
 [Q_j+i+2h,\, Q_j+i+3h).
\end{equation}
Both lie in $I$ for large $k$. If they contain primes $p=P_j-x$, $q=Q_j+y$, then
\[
 4h+i\le x<5h+i,\qquad 2h+i\le y<3h+i.
\]
Thus $a=z-j+x$, $b=z+j+y$ are positive and $S+1<p<q$. The centres have the same parity, so $2C=x-y$ is even and positive. To keep track of the rounding put
\[
 R=2(z^2-2jS-j^2),\qquad -4z\le R\le0,
\]
where the lower bound follows from $2jS+j^2\le(z+1)^2-1$. Substituting in \eqref{mar1} and \eqref{mar2} gives
\begin{align*}
 2(E-Cq-S)&=z(x+3y)+R+j(x-y)+y(x+y),\\
 2((C+1)p-E)&=2S-z(3x+y)-R-j(x-y)-x(x+y)-2a.
\end{align*}
The terms involving $R$, $j(x-y)$, $x(x+y)$, $y(x+y)$ and $2a$ are all $O(D+jh+h^2)=o(X)$ uniformly. Since $x+3y\ge10h$ and $3x+y\le22h$, the two doubled margins are at least
\[
 (10\sqrt c-o(1))X\qquad\text{and}\qquad
 (1-22\sqrt{2c}-o(1))X,
\]
respectively. Both are positive. Thus \eqref{eqgap} holds for \emph{any} prime in each interval.

\subsection*{One length suffices for infinitude}
The derivative of $\sqrt{2jS+j^2}$ is $(S+j)/\sqrt{2jS+j^2}>10h$ throughout this range for large $k$. Even after rounding, consecutive $P_j$ are more than $h$ apart, as are consecutive $Q_j$. Left and right starts lie on opposite sides of $2S$. All starts in \eqref{pairs} are therefore distinct. The number of paired windows is $(c+o(1))D$.

Call a start $w\in\mathcal W$ \emph{poor} if $[w,w+h)$ contains fewer than $h/(2\log X)$ primes. Suppose that at most $cD/4$ starts are poor. Each spoils at most one pair of windows, so at least $cD/2$ pairs remain for large $k$.

Each remaining pair of windows gives at least $(h/(2\log X))^2$ prime pairs. A given prime $p$ belongs to at most $h$ left windows, and each left window has just one partner. Dividing by this possible multiplicity gives at least
\[
 \frac{cD}{2h}\left(\frac h{2\log X}\right)^2
 =\frac{cX}{8(\log X)^2}\gg \frac{2^k}{k^2}
\]
distinct prime pairs at this length.

Now take $n=n_0$. Each poor start contributes at least $1/4$ to the sum in Theorem~\ref{local-ms}, so there are only $o(D)$ such starts. This proves the existence of a primitive weird number for every sufficiently large $k$, and hence Erd\H os 470(ii).

\subsection*{Why the counts at different lengths add}
When $n$ increases by one, $h$ doubles and $D$ halves. The larger prime records which length produced it. Indeed $q-2S=z+j+y$ and $h=o(D)$, so for large $k$
\[
       0.9\sqrt c\,D < q-2S < 1.6\sqrt c\,D .
\]
These ranges are disjoint since $1.6/2<0.9$. Summing over $\gg k$ lengths will supply the missing factor of $k$. For this we need only a fixed bound on the proportion of poor starts at each length.

\begin{lemma}[Prime windows at many lengths]\label{prime-window}
There is a constant $0<\delta_0<1/1000$ such that for every fixed $0<\delta\le\delta_0$ and all sufficiently large $k$, at most $cD/4$ starts are poor at each integer $n$ with
\[
                    \delta k/2\le n\le\delta k .
\]
\end{lemma}

Part~\ref{analytic-part} proves this lemma together with Theorem~\ref{local-ms}. For fixed $\delta$ the interval contains $\delta k/2+O(1)$ integers, all satisfying \eqref{range} for large $k$. Taking $\delta=\delta_0$ and summing over them gives $W(k)\gg 2^k/k$.

\subsection*{Where the products land}
The difference $a-b=x-y-2j$ lies between $h-o(h)$ and $3h$. Since $ab=O(D^2)=o(Xh)$,
\[
 X_k-Tpq=T\big(4X-4+(X-2)(a-b)+ab\big)\asymp T^2h .
\]
In particular the products lie strictly below $X_k$.

Given $\varepsilon>0$, take $\delta=\min(\delta_0,\varepsilon)$ in Lemma~\ref{prime-window}. There are still $\gg_\varepsilon k$ lengths, and at each one
\[
 0<X_k-Tpq\ll 2^{7k/3+n}=o(X_k^{7/9+\varepsilon}).
\]
Distinct pairs give distinct integers, proving \eqref{above}.

\section{Necessary conditions from the divisor sums}\label{rows}
To bound the whole family we start afresh from weirdness. We use Iannucci's description of divisor sums \cite[\S\S 2--3]{I} and Pickett's progression of remainders \cite[\S\S 1--2]{ratios}. For short intervals we keep track of the first quotient as well as the length of the progression. The quotient will tell us where to look for the smaller prime.

\subsection*{One row for each possible coefficient}
Let $N=Tpq\in\mathcal A_k$, where $T=2^k$, $S=2T-1$ and $2<p<q$ are prime. Every proper divisor $d$ of a primitive weird number is deficient. Otherwise $d$ would either be weird or be a sum of distinct proper divisors. In the latter case scaling the sum by $N/d$ would give a forbidden representation of $N$. Applying deficiency to $Tp$ gives $S-p<0$.

Write $r=p-S$ and $E=\sigma(N)-2N=S(p+1)-rq$. Binary expansion realizes every
\[
 iq+ap+t,\qquad 0\le i,a,t\le S,\quad i,a,t\in\Z,
\]
as a sum of distinct proper divisors, using three disjoint sets of powers of two times $q,p,1$. In particular $E>S$, so $rq<Sp$ and $0<r<S$. Also $E<Sp$ since $rq>S$. Write $J=\lfloor E/q\rfloor<S$. For $0\le i\le J$ divide $E-iq$ by $p$. The quotient is less than $S$ and the remainder must exceed $S$. We have proved
\begin{equation}\label{row}
 E=iq+a_i p+S+b_i,\qquad a_i\ge0,\quad 0<b_i<r .
\end{equation}
Set $L=a_0$ and $b=b_0$. The first row gives
\begin{equation}\label{entry}
 Sp=rq+Lp+b,\qquad
 q=\left\lfloor\frac{(S-L)(S+r)}r\right\rfloor .
\end{equation}
Thus $r,L$ determine the pair.

For example, return to $p=977$ and $q=1069$ in \ssec{gap}. Here $r=466$ and $J=1$, and the two rows are
\[
 1604=977+511+116=1069+511+24.
\]
Increasing the coefficient of $q$ by one decreases the coefficient of $p$ by one. The remainder drops by $1069-977=92$. With more rows, the same step must persist.

\begin{lemma}[Two endpoints of a run]\label{run}
If $J=0$, then $Lp<q$ and $L+1\ll S/r$. If $J\ge1$, there is an integer $\ell\ge1$ such that, writing $d=q-\ell p$ and $U=\ell r+L$, we have
\begin{align}
 &a_i=L-i\ell,\quad b_i=b-id,\quad J|d|<r,\quad
      J\ell\le L<(J+1)\ell, \label{line}\\
 &q\asymp \ell S,\quad r\asymp S/\ell,\quad
      0<|S-U|\ll \frac S{J\ell^2},\qquad J\le\ell+|S-U| .\label{u}
\end{align}
In particular $J\ell\ll\sqrt S$ when $\ell^4\le S$.
\end{lemma}

\begin{proof}
For $J=0$ we have $Lp<E<q$ and $q/p<S/r$ by \eqref{entry}. Otherwise $q=(a_i-a_{i+1})p+b_i-b_{i+1}$. Since $2r<p$, there is only one possible integer step $a_i-a_{i+1}=\ell$. It is positive since $q>p$, and $d\ne0$ since $q$ is prime. The first and last remainders give $J|d|<r$, hence $J<r$. The last quotient satisfies $0\le a_J<\ell$, since $a_Jp+S+b_J<q<\ell p+r$ and $r<S$. This proves \eqref{line}.

We have $q\asymp\ell S$ since $|d|<r<p/2$. Consequently $rq<Sp$ gives $\ell r\le 2S$. In the other direction, use $L+1\le(J+1)\ell\le r\ell$ and $q\le2\ell p$ in \eqref{entry} to get $S\le3\ell r$. Now
\begin{equation}\label{dev}
 (S-U)p=rd+b .
\end{equation}
This cannot vanish since $0<b<r$. The right side has modulus at most $r^2/J+r\le 2r^2/J$, proving the width bound in \eqref{u}.

For the length bound we use the interpolation argument of \cite[\S 2]{ratios} in these coordinates. Suppose that $J>\ell+|S-U|$. Then $t=S-\ell r=L+(S-U)$ satisfies $0<t<(\ell+1)J$ by \eqref{line}. For real $v\in[0,J]$ the linear interpolation $b-vd$ stays in $(0,r)$, so
\[
 0<(\ell+1)(b-vd)<(\ell+1)r<p .
\]
On the other hand \eqref{dev} gives
\[
 (\ell+1)(b-vd)=\big((\ell+1)(S-U)-d\big)p+
                   \big(t-(\ell+1)v\big)d .
\]
At $v=t/(\ell+1)$ this is a multiple of $p$, a contradiction. Finally, if $J\le2\ell$ use $\ell^4\le S$. Otherwise $J/2<|S-U|\ll S/(J\ell^2)$. Both give the asserted square-root bound.
\end{proof}

Yu \cite{Yu} gives the related bound $J^2<S$. For counting, we also need the bound on the nonzero integer $S-U$ and the fact that $\ell,J,U$ determine the pair when $J\ge1$. Indeed $\lfloor U/\ell\rfloor=r+J$ by \eqref{line}. Thus $r$ and then $L$ are determined. Summing first over $U$ yields the preliminary bound
\begin{equation}\label{coarse}
 W(k)\ll \sum_{1\le r<S}\frac Sr+
   \sum_{\ell\ge1}\sum_{1\le J<S}\frac S{J\ell^2}
 \ll S\log(2S).
\end{equation}
The strict exclusion of $U=S$ lets us count at most $O(S/(J\ell^2))$ integers even when this quantity is small.

\subsection*{Coordinates for a short interval}\label{coord}
For the next two sections fix $x$ large and count pairs with $x-H<Tpq\le x$, where $0\le H\le x^{7/9}$. Since $p,q>S\ge T$, only $T<x^{1/3}$ contributes. At a fixed exponent put
\[
 Y=S^{1/3},\qquad B=x/T^3,\qquad V=HT/x .
\]
Here $B\ge1$ and $V\le T^{1/3}B^{-2/9}\le Y$. Since $x-H\ge x/2$ and $S<p<2S$,
\begin{equation}\label{box}
 q\asymp SB,\qquad r\ll S/B,\qquad
 |pq-p'q'|\le H/T=T B V\le S B V .
\end{equation}
The middle bound follows from $rq<Sp$. At fixed $p$ the diameter of the possible $q$ is $O(BV)$. By \eqref{entry} the diameter of $L$ is $O(1+V)$, since $r/p\ll 1/B$. Thus each $p$ has at most $O(1+V)$ partners. When $J\ge1$ we also have $\ell\asymp B$ by Lemma~\ref{run}.

\section{The logarithmic saving at the critical length}\label{endpoint}
Take $H=x^{7/9}$. We will confine both primes to intervals long enough for an elementary sieve. We give the sieve here since it is also used in the global count and in the prime-window argument.

\begin{lemma}[Rough integers]\label{rough}
For $z\ge2$ an interval of $N\ge z^4$ consecutive positive integers contains $O(N/\log z)$ integers having no prime factor at most $z$.
\end{lemma}
\begin{proof}
Put
\[
 w_d(m)=\prod_{p\mid d}\big(1/p-\ind_{p\mid m}\big),\quad
 H_z=\sum_{d\le z}^{*}1/d,\quad
 V_z(m)=H_z^{-2}\left(\sum_{d\le z}^{*}w_d(m)\right)^2 ,
\]
where the star restricts $d$ to squarefree integers. Separating square factors gives $\sum_{j\le z}1/j\le\zeta(2)H_z$. The weight is nonnegative and equals one on the integers in question. By the Chinese remainder theorem the average of $w_dw_e$ over a period of length $\operatorname{lcm}(d,e)$ is zero for $d\ne e$ and $d^{-1}\prod_{p\mid d}(1-1/p)\le1/d$ for $d=e$. The incomplete periods cost $O(\sum_{d,e\le z}de)=O(z^4)$ before normalization. The sum of $V_z$ is therefore $O(N/\log z)$.
\end{proof}

\subsection*{Localization of the smaller prime}
The total from $T<x^{1/(3+1/1000)}$ is $O(x^{1/(3+1/1000)}\log x)$ by \eqref{coarse}. For the remaining exponents,
\begin{equation}\label{near}
 B\le S^{1/1000},\qquad \log S\asymp\log x .
\end{equation}
For small first quotients $L$ the product locates $p$. For large $L$ the progression does.

\emph{Small quotients.} We first compare two arbitrary pairs, writing $p=S+r$, $p'=S+s$ with $r\le s$. Then
\begin{align}
 S(s-r)(S^2-rs)&=S p^2s-S(p')^2r \notag\\
 &\le rs\,S B V+(L+1)p^2s .\label{compare}
\end{align}
Indeed substitute \eqref{entry} on both sides and discard the nonpositive term from the second quotient and remainder. This comparison holds for every $H\le x^{7/9}$ and all first quotients.

Now suppose both first quotients are at most $Y$. Since $sB\ll S$ and $V\le Y$, the right side is $O(YS^2s)$. For $r\le s\le S$ we have $s(S^2-rs)\ge S^2(s-r)$. Thus
\[
 S^3(s-r)^2\ll YS^2s^2,\qquad s-r\ll Y^2/B .
\]
The quadratic estimate still works when $s$ approaches $S$, where the linear bound from \eqref{compare} deteriorates.

\emph{Large quotients.} Suppose $L>Y$. We have $J\ge1$, since $J=0$ would imply $L<q/p\ll B$. Also $\ell\asymp B$ and $\ell^4\le S$ for large $x$. Lemma~\ref{run} gives $Y<L\le 2J\ell\ll\sqrt S$, whence
\[
 |\ell r-S|\le L+|U-S|
 \ll \sqrt S+\frac S{Y\ell}\ll Y^2/B .
\]
For each of $O(B)$ steps $\ell$ this puts $p$ in an interval of length $O(Y^2/B^2)$.

\subsection*{Two applications of the sieve}
For any admissible $p$ the interval for $q$ has length $O(BY)$ by \eqref{box}. Enlarge the intervals if needed to the indicated lengths. All three lengths $Y^2/B$, $Y^2/B^2$ and $BY$ exceed $S^{1/4}$ for large $S$. With $z=S^{1/20}$, Lemma~\ref{rough} bounds the number of pairs at this exponent by
\[
 \ll\left(\frac{Y^2}{B\log S}
          +B\frac{Y^2}{B^2\log S}\right)\frac{BY}{\log S}
 \ll \frac S{(\log x)^2}.
\]
Summing geometrically over $T=2^k<x^{1/3}$ and restoring the smaller exponents proves \eqref{edge}.

\section{Counting points near lines}\label{lattice}
In a shorter interval a given $p$ may have room for just one $q$, so the second sieve may save nothing. We shall count integer points along lines of constant $\ell p+q$. On each such line, moving $p$ by one changes $pq$ by roughly $|q-\ell p|$. This gives strong control except near $q=\ell p$, where few lines can occur.

Retain the notation of \eqref{box} for $0\le H\le x^{7/9}$. The target at one exponent is
\begin{equation}\label{per}
 \#\{m\in\mathcal A_k:x-H<m\le x\}\ll Y+Y^2 V .
\end{equation}
If $B>Y^2$, the bound $r\ll S/B$ leaves $O(Y)$ first primes and the partner bound after \eqref{box} suffices. Assume $B\le Y^2$. No restriction such as \eqref{near} is needed.

\subsection*{Reduction to a bounded number of steps}
Choose an absolute $C$ large enough that $L\le CB$ when $J=0$, using $Lp<q$ and \eqref{box}. First consider $L\le Y+CB$.

If $r\le S/2$, compare any two gaps $r\le s\le S/2$ by \eqref{compare}. Since $S^2-rs\gg S^2$ and $s\ll S/B$, we get
\[
 s-r\ll \frac{rsBV}{S^2}+\frac{(L+1)s}{S}
      \ll 1+Y/B\ll Y .
\]
The bound $O(1+V)$ on the number of partners again suffices.

If $r>S/2$, then $B\ll1$ and $L\ll Y$. The identity
\[
 S(p+q)=pq+Lp+b
\]
shows that $p+q$ has only $O(Y)$ possible integer values, since the product diameter is $O(SV)$. For pairs with $q-p\ge Y^2$, at fixed sum the absolute difference of two products is $|p-p'|\,|q-p'|$. Taking $p'\le p$ shows this is at least $|p-p'|Y^2$. Thus each sum costs $O(1+SV/Y^2)=O(1+YV)$ pairs. The remaining pairs have $|q-p|<Y^2$.

Now consider $L>Y+CB$. Here $J\ge1$ and Lemma~\ref{run} gives
\[
 |q-\ell p|<r/J\ll S/L\ll Y^2,\qquad \ell\asymp B .
\]
Since $rB\ll S$, we have
\[
 |pq-\ell S^2|\le p|q-\ell p|+\ell r(p+S)\ll S^2.
\]
Also the product diameter $SBV$ is at most $S^2$ since $B\le Y^2$ and $V\le Y$. Thus only $O(1)$ integers $\ell$ can occur. Include the remaining small-quotient pairs from the preceding paragraph by adjoining the step $\ell=1$ when $B\ll1$.

\subsection*{A lattice count at one step}
Fix a step $\ell$. We label the lines by $a$ and now use $d$ for the absolute value of the difference in Lemma~\ref{run}. Thus
\begin{equation}\label{tag}
 a=\ell p+q,\quad d=|q-\ell p|,\qquad
 a^2=4\ell pq+d^2 .
\end{equation}
Now $a\asymp SB$ and $d\ll Y^2$. When $d\le YB$, we have $d^2\ll Y^3 B=SB$ by using both bounds on $d$. Thus $a^2$ has diameter $O(SB^2 V+SB)$ and there are $O(1+BV)$ labels $a$. At fixed $a$, the bound on $|a-2\ell p|$ gives $O(1+\min(Y,Y^2/B))$ choices for $p$. As $B\le Y^2$, the resulting count is
\[
 \ll (1+BV)\min(Y,Y^2/B)\ll Y+Y^2V .
\]

For larger $d$, take successive dyadic ranges $R<d\le 2R$, starting at $R=YB$ and ending with $R\ll Y^2$. Treat the two signs of $q-\ell p$ separately. By \eqref{tag} the number of labels is $O(1+BV+R^2/(SB))$. At a fixed label we have two bounds. The distance restriction allows $O(1+R/B)$ first primes. Moreover
\[
 pq-p'q'=(p-p')(q-\ell p'),\qquad
 q-\ell p'=\tfrac12\big((q-\ell p)+(q'-\ell p')\big),
\]
so the second factor has modulus at least $R$. By \eqref{box} the count on this range is therefore
\begin{align*}
 &\ll \left(1+BV+\frac{R^2}{SB}\right)
       \left(1+\min\left(\frac RB,\frac{SBV}R\right)\right)\\
 &\ll R(1/Y+V)+SBV/R .
\end{align*}
For the $BV$ term use $R/B$ in the minimum, and for $R^2/(SB)$ use $SBV/R$. The remaining terms use $YB\le R\ll Y^2$. The increasing terms sum geometrically to $O(Y+Y^2V)$, and the decreasing term sums to $O(SV/Y)$. This proves \eqref{per}.

Finally, as $T$ runs through powers of two below $x^{1/3}$,
\[
 \sum Y\ll x^{1/9},\qquad
 \sum Y^2 V\ll \frac Hx\sum T^{5/3}\ll Hx^{-4/9}.
\]
This proves \eqref{latticebound}.

\section{Counting up to a size cutoff}\label{global}
It remains to bound $P(x)$ from above. Pickett \cite[\S\S 2--3]{ratios} groups pairs by the size of $p-S$ and the length of the run. We sum directly over the steps $\ell$ allowed by $Tpq\le x$. For long runs we can sieve $p$ and then $q$. For short runs the interval for $q$ can be too short, but fixing the quotient $L$ makes $q$ a function of $p$ by \eqref{entry}. We give a differencing proof of the curved-graph estimate of \cite[\S 3]{ratios} in the range we need.

\subsection*{A sieve along a curved graph}
Expanding the weight of Lemma~\ref{rough} gives
\begin{equation}\label{sieveweights}
 V_z(m)=\sum_{d\le z^2}c_d\ind_{d\mid m},\qquad
 \sum_d |c_d|\le z^4,\qquad 0\le\sum_d c_d/d\ll 1/\log z.
\end{equation}
Indeed, for each of the two squarefree indices $u\le z$ the coefficient sum in absolute value is at most $\prod_{p\mid u}(1+1/p)\le u$. Multiply the two expansions and use the least common multiple for simultaneous divisibility. The final bound is the average over a full period, as in the lemma.

\begin{lemma}\label{curve}
Suppose $1\le\ell\le S^{1/100}$, $0\le L\le S/2$, and $r$ runs over an interval of at most $N$ consecutive positive integers with $r\asymp S/\ell$, where $S^{9/10}\le N\le C S$ for fixed $C$. The number of $r$ for which both
\[
 S+r,\qquad \lfloor G(r)\rfloor,\qquad
 G(r)=S-L+\frac{S(S-L)}r
\]
are prime is $O(N/(\log S)^2)$, with the constants in $r\asymp S/\ell$ fixed.
\end{lemma}

\begin{proof}
Take $z=S^{1/1000}$. For $d,e\le z^2$ we first count the simultaneous conditions
\[
 r\equiv -S\pmod d,\qquad \{G(r)/e\}\in[0,1/e),
\]
where braces denote fractional part. The latter is equivalent to $e\mid\lfloor G(r)\rfloor$. Write $r=r_0+dm$ and $e_1(t)=\exp(2\pi i t)$. For any integer $1\le j\le Q=\lfloor S^{1/25}\rfloor$, the phase $\phi(m)=jG(r_0+dm)/e$ has decreasing second derivative satisfying
\[
 S^{-1.002}\ll \phi''(m)\asymp\frac{jd^2\ell^3}{eS}\ll S^{-0.92}.
\]
We give the cancellation estimate explicitly. Let $U=\lfloor S^{2/5}\rfloor$. For $1\le u<U$, the derivative of $\phi(m+u)-\phi(m)$ is monotone and between $c u S^{-1.002}$ and $1/2$ on the overlap, for $S$ large. Its exponential sum is $O(S^{1.002}/u)$. Indeed for a phase $g$ with monotone successive differences in $[\lambda,1/2]$, telescope
\[
 e_1(g(m))=\frac{e_1(g(m+1))-e_1(g(m))}
 {e_1(g(m+1)-g(m))-1}.
\]
The reciprocal denominator has supremum and total variation $O(1/\lambda)$ by the cotangent formula. The last term may be bounded separately.

Extend $e_1(\phi(m))$ by zero outside the interval of summation. Sum $U$ translates, apply Cauchy--Schwarz over their union of length $O(S)$ and expand the square. Dividing by $U^2$ gives
\[
 \left|\sum_m e_1(\phi(m))\right|^2
 \ll \frac S{U}\left(S+\sum_{1\le u<U}\frac{S^{1.002}}u\right)
 \ll S^{1.62}.
\]
Thus we have a bound $O(S^{0.81})$ at each frequency.

For $e>1$ bound $\ind_{[0,1/e)}$ below and above on $\R/\Z$ by functions $f_-,f_+$ with linear ramps of width $\rho=S^{-1/50}$ at the endpoints. These ramps fit since $1/e\ge S^{-0.002}$. For $e=1$ take both functions equal to one. Their means are $1/e+O(\rho)$. For the Fej\'er means $\sigma_Q f_\pm$ the bounds become
\[
 \sigma_Q f_- - E_Q\le\ind_{[0,1/e)}\le \sigma_Q f_+ + E_Q,
 \qquad E_Q\ll\frac{\log(2Q)}{\rho Q}.
\]
Indeed the uniform approximation error is bounded by integrating the Fej\'er kernel $\ll\min(Q,1/(Q\dist{t}^2))$ against $\dist{t}/\rho$. Each coefficient has modulus at most one. For an interval of $N'\le N$ integers the progression has $N'/d+O(1)$ terms, so the simultaneous count is
\[
 \frac{N'}{de}+O\big(1+NS^{-0.02}\log S+Q S^{0.81}\big).
\]
Both prospective primes exceed $z$. Majorize by $V_z(S+r)V_z(\lfloor G(r)\rfloor)$ and expand by \eqref{sieveweights}. The main term is $O(N/(\log S)^2)$. Even after multiplication by $z^8=S^{0.008}$ the error is $O(S^{0.858}+NS^{-0.012}\log S)$, which is $o(N/(\log S)^2)$ since $N\ge S^{0.9}$.
\end{proof}

\subsection*{One exponent at a time}
For $Tpq\le x$ retain $B=x/T^3\ge1$ and the cutoff \eqref{near}. The discarded smaller exponents contribute $o(x^{1/3}/\log x)$ by \eqref{coarse}. Now we know only $q\ll SB$, without a comparable lower bound in terms of $B$.

If $J=0$, then $Lp<q$ and \eqref{entry} gives $Sp\le(r+1)q+b\le 3rq$. Thus $r\gg S/B$. In a dyadic range $R\le r<2R$ we have $O(S/R)$ choices of $L$ per $r$ by Lemma~\ref{run}. There are $O(R/\log S)$ choices with $p$ prime by Lemma~\ref{rough}, since $R\gg S^{0.999}$. The $O(1+\log B)$ ranges cost $O((1+\log B)S/\log S)$ in total.

For $J\ge1$ fix $\ell\ll B$ by \eqref{u}, so that $\ell\le S^{1/100}$ for large $S$. Use a dyadic block $A\le J<2A$. By Lemma~\ref{run},
\[
 r\asymp S/\ell,\quad A\ell\le L<2A\ell,\quad
 |\ell r+L-S|\ll S/(A\ell^2),\quad A\ell\ll\sqrt S .
\]
In particular $r$ lies in an interval of length $O(A+S/(A\ell^3))$. At fixed $r$, \eqref{line} confines $q$ to distance $O(S/(A\ell))$ from $\ell p$. Also \eqref{entry} gives an interval of length $O(A\ell^2)$ as $L$ varies. Set
\[
 R_1=A+\frac S{A\ell^3},\qquad R_2=\min\left(A\ell^2,\frac S{A\ell}\right).
\]
The product $R_1R_2\le2S/\ell$ follows by bounding each summand of $R_1$ with a different choice in $R_2$.

For $A\ge S^{1/25}$ both $R_1$ and $R_2$ are $\gg S^{1/25}$, since $A\ell\ll\sqrt S$. Applying Lemma~\ref{rough} with $z=S^{1/1000}$ first to $p$, then to $q$ at each $p$, gives $O(S/(\ell(\log S)^2))$ pairs.

For $A<S^{1/25}$ fix $L$ first. The interval for $r$ now has length $O(S/(A\ell^3))$. In Lemma~\ref{curve} take $N$ a sufficiently large constant times $S/(A\ell^3)$, which is at least $S^{0.93}$, and intersect with the range $r\asymp S/\ell$. Formula~\eqref{entry} gives exactly the second prime in that lemma. Summing over $O(A\ell)$ values of $L$ gives $O(S/(\ell^2(\log S)^2))$ pairs.

There are $O(\log S)$ dyadic blocks. Summing over them and then over $\ell\ll B$ gives at most $O((1+\log B)S/\log S)$ pairs at the fixed exponent, including $J=0$. Write $8^K\le x<8^{K+1}$. On the retained range $\log S\asymp\log x$ and $\log B\ll 1+K-k$. Since
\[
 \sum_{1\le k\le K}2^k(1+K-k)\ll 2^K\le x^{1/3},
\]
we obtain $P(x)\ll x^{1/3}/\log x$. The size cutoff was used in bounding the range of steps. This argument leaves open a matching upper bound for $W(k)$ without a cutoff.

\section{From the clusters to the counting laws}\label{deductions}
The cluster bound \eqref{above} suffices for all the lower bounds on concentration. At the critical length \eqref{edge} saves a logarithm. Below it, cutting a slightly longer cluster into pieces gives the lower bound matching \eqref{latticebound} in the exponent down to $\theta=5/9$.

\begin{proof}[Proof of Theorems~\ref{main} and \ref{critical}]
The pair bound was proved in \ssec{windows}. Given large $x$, take the last $X_k\le x$. Since $X_k>x/8$, \eqref{above} at exponent $4/5$ gives $P(x)\gg x^{1/3}/\log x$. This completes the count by \ssec{global}. For $\theta>7/9$, combine \eqref{above} with the global upper bound at $X_k$. For $\theta\le7/9$, monotonicity and \eqref{edge} give $\Delta_\theta(x)/P(x)\ll1/\log x$ for every large $x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{profile}]
The maximum exists because the counts have a finite nonempty range of integer values. Write $a(\theta)=\min(\theta-4/9,1/3)$. For $5/9\le\theta\le7/9$, \eqref{latticebound} with $H=x^\theta$ gives $F_\theta(X)\ll X^{\theta-4/9}$ since $\theta-4/9\ge1/9$. For larger $\theta$ apply Theorem~\ref{main}.

Conversely, fix $0<\delta<1/100$. Put $\beta=7/9+\delta$, $t=\min(\theta,7/9)$ and take the last $w=X_k\le X$. The cluster $(w-w^\beta,w]$ is contained in $[X/16,X]$ for all large $X$, since $w>X/8$. Subdivide it from the right into at most $1+16X^{\beta-t}$ pieces of length at most $X^t/16$. At each right endpoint $y$ this length is at most $y^t\le y^\theta$. By \eqref{above},
\[
 F_\theta(X)\gg_\delta \frac{X^{1/3-\beta+t}}{\log X}
 =\frac{X^{a(\theta)-\delta}}{\log X}.
\]
The threshold for $X$ is independent of $\theta$. Letting $\delta$ be arbitrarily small proves \eqref{maxprofile}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{gaps}]
Put $x=X_k$ and $y=x-x^{4/5}$. If $P(x)\log x/x^{1/3}$ had a limit, it would be finite by Theorem~\ref{main}. Since $y/x\to1$, we would have $(P(x)-P(y))\log x/x^{1/3}\to0$, contradicting \eqref{above}.

For all large $k$ choose two distinct members $a<b$ of $\mathcal A$ in $(y,x]$. If $a=w_i$, then $w_{i+1}\le b$ even if primitive weird numbers outside $\mathcal A$ intervene. Hence
\[
 0\le \frac{w_{i+1}-w_i}{w_i}\le\frac{b-a}{a}\le 2x^{-1/5}.
\]
The indices tend to infinity because $y\to\infty$.
\end{proof}

This completes the deductions about primitive weird numbers. It remains to prove the two facts about primes used in \ssec{windows}.

\Needspace{16\baselineskip}
\part{Primes near powers of two}\label{analytic-part}
\section{One estimate for both prime counts}\label{test}
Return to the windows of \ssec{windows}. Throughout Part~\ref{analytic-part}, $L$ denotes $\log X$. For $X=2^{k+2}$ and each integer $n_0\le n\le k/1000$ with $n_0=\lfloor(k/3)^{1/10}\rfloor$, put
\[
 h=2^{\lfloor k/3\rfloor+n},\quad D=X/h,\quad
 I=[X-D,X+D),\quad \mathcal W=[X-D,X+D-h]\cap\Z .
\]
Write $\pi_h(w)$ for the number of primes in $[w,w+h)$. We shall prove, uniformly in $n$ for all sufficiently large $k$,
\begin{equation}\label{variance}
 \frac1{|\mathcal W|}\sum_{w\in\mathcal W}
 \left(\frac{\pi_h(w)}{h/\log X}-1\right)^2\ll \frac nk .
\end{equation}

At $n=n_0$ the right side tends to zero, giving Theorem~\ref{local-ms}. For Lemma~\ref{prime-window}, each poor start, where $\pi_h(w)<h/(2L)$, contributes at least $1/4$ to the sum. There are therefore at most $C_0 Dn/k$ such starts for an absolute $C_0$. Choose $0<\delta_0<1/1000$ with $C_0\delta_0<c/4$, where $c=2^{-12}$. For fixed $0<\delta\le\delta_0$ the range $\delta k/2\le n\le\delta k$ lies in \eqref{range} eventually, and the lemma follows.

\subsection*{Testing primes against their own error}
The error $O(\sqrt X\,L^4)$ in \eqref{plain} is larger than the expected weighted count $h$ in one window, but small compared with the length of $I$. How can we exploit that longer interval while retaining information at scale $h$?

Following Pickett \cite[\S\S 4--8]{grp}, we expand the square and count how many windows contain each pair of integers. This gives a triangular weight. Sieving its sum over primes leads to a grid of products, which \S\S\ref{rect}--\ref{finish} reduce to quadratic phases. Two facts let us take $n=n_0$. In the sampling step (\ssec{quad}), $h^3/X$ still outgrows every fixed power of $\log X$. The twisted prime sums in \ssec{phases} control the quadratic phases even at this length.

Put $f(r)=\ind_I(r)(\lambda(r)-1)$, where $\lambda(r)$ is $\log r$ for primes and zero otherwise. For $w\in\mathcal W$,
\[
 \frac1h\sum_{w\le r<w+h} f(r)
   =\frac{\pi_h(w)}{h/L}-1+O(1/h),
\]
since $|\log p-L|\ll D/X=1/h$ on $I$. Set
\[
 \tent(x)=\sum_{r\in\Z} f(r)\frac{(h-|x-r|)_+}{h^2},\qquad x\in\R .
\]
Integers $x,r$ share exactly $(h-|x-r|)_+$ windows with $w\in\Z$. Thus
\begin{equation}\label{testid}
 \frac1{h^2}\sum_{w\in\Z}\left(\sum_{w\le r<w+h} f(r)\right)^2
    =\sum_{r\in\Z}f(r)\tent(r)
    =\sum_{p\in I}\log p\,\tent(p)-\sum_{r\in I\cap\Z}\tent(r).
\end{equation}
The extra windows at the ends of $I$ contribute nonnegative terms. The weights defining $\tent$ sum to one, by linear interpolation between successive integers. Thus $\tent$ is supported on $[X-D-h,X+D+h]$ and satisfies
\begin{equation}\label{smooth}
             -1\le \tent\ll L,\qquad \Lip(\tent)\ll L/h .
\end{equation}
The lower bound saves a logarithm in the sieve. The Lipschitz bound lets us pass from products of integers to continuous variables.

\subsection*{How much cancellation is needed?}
Write $F=\negli(T)$ if $|F|\ll_J T L^{-J}$ for every fixed $J>0$, uniformly in the indicated parameters as $k\to\infty$. We will use
\[
  G=\frac{h^3}{X}=\frac{h^2}{D}\asymp 2^{3n},\qquad
  \frac{D}{\sqrt X}\gg X^{1/6-1/1000}.
\]
Both grow faster than any power of $L$ uniformly in \eqref{range}. The first measures how well we can approximate the product grid in \ssec{quad}. The second absorbs the square-root error in \eqref{plain}.

The triangular kernel has mass one on the integers, so $\sum_{r\in\Z}\tent(r)=\sum_r f(r)\ll\sqrt X\,L^4$ by \eqref{plain}. Restoring the two boundary strips in both sums on the right of \eqref{testid} costs $O(hL^2)$ by \eqref{smooth}. Replacing $\log p$ by $L$ there costs $O(DL/h)$. Thus the left side equals
\[
 L\sum_p \tent(p)+O\big(\sqrt X\,L^4+hL^2+DL/h\big).
\]
All three errors are $\negli(D)$. Since $|\mathcal W|\asymp D$ and $L\asymp k$, the desired mean square $O(n/k)$ follows once we prove
\begin{equation}\label{upper}
                         \sum_{p} \tent(p)\le C_1 nD/L^2 .
\end{equation}
Here $C_1$ is absolute. The direction of this inequality will matter when we remove composite terms.

\section{Stopping the sieve at the right factor}\label{sieve}
Sieving up to $\sqrt{2X}$ would leave factors too short for the averaging in \ssec{rect}. We stop near the cube root and treat the surviving composites separately.

Suppose we multiply together prime factors at most $y$ until the product first reaches $Y$. The product is then below $Yy$. We want the complementary factor to be at least $Y$ too, so we arrange that $Y^2y\le X/4$. We also need $Y/h$ large to average over rows in \ssec{rect}. We take
\[
 y=2^{\lfloor k/3\rfloor-4n},\qquad Y=2^{\lfloor k/3\rfloor+2n}=2^n h .
\]
The price is a range $(y,Y)$ of possible least prime factors. Its $6n$ dyadic intervals account for the $n$ in \eqref{upper}.

We need the following bounds for real coefficients of modulus at most one.
\begin{align}
 \sum_{1\le d<Y} a_d\sum_{\substack{r\ge1\\d\mid r}}\tent(r)&=\negli(D),\label{typeI}\\
 \sum_{m,\ell\ge Y} a_m b_\ell \tent(m\ell)&=\negli(D).\label{typeII}
\end{align}
Section~\ref{linear} proves the linear estimate \eqref{typeI}. Sections~\ref{phases}--\ref{finish} prove the bilinear estimate \eqref{typeII}.

\subsection*{A cancellation by the smallest prime}
Write $P^-(r)$ for the least prime factor, taking $P^-(1)=\infty$. To detect $P^-(r)>y$, sum $\mu(d)$ over squarefree $d\mid r$ built from primes at most $y$. Retain precisely the terms with
\[
 d<Y \quad\text{or}\quad
 \bigl(d\ge Y,\quad d/P^-(d)<Y,\quad P^-(d)\le P^-(r/d)\bigr).
\]
The retained sum is still the desired indicator. Indeed, if $p=P^-(r)\le y$, pair each squarefree $d_0$ missing $p$ with $pd_0$. If $d_0<Y$, both are retained, since $p\le P^-(r/(pd_0))$ and $(pd_0)/p=d_0$. For $d_0\ge Y$, the complementary factor $r/d_0$ contains $p<P^-(d_0)$, while $pd_0$ exceeds the stopping point because $(pd_0)/p=d_0$. Thus the signs cancel in all retained pairs. If $P^-(r)>y$, only $1$ occurs.

After multiplication by $\tent(r)$ and summation, the terms with $d<Y$ satisfy \eqref{typeI}. In the other terms $Y\le d<Yy$ and $r/d\ge Y$ since $r\ge X-2D>Y^2y$ on the support. All restrictions except the last comparison are now on one factor alone.

\subsection*{Separating the two least prime factors}
We must separate $u=P^-(d)$ from $v=P^-(r/d)$. Write $e(t)=\exp(2\pi i t)$. For integers $1\le u,v\le 3X$, expand $\ind_{u\le v}=\ind_{[0,3X]}((v-u)\bmod 8X)$ in additive characters modulo $8X$. Each character separates the variables. The normalized coefficients have absolute sum $O(L)$ by the geometric-sum bound, a loss absorbed by \eqref{typeII} applied to real and imaginary parts.

The sum over $P^-(r)>y$ is consequently $\negli(D)$. Its composite terms with $P^-(r)\ge Y$ also total $\negli(D)$, by the unique decomposition $r=p\ell$ with $Y\le p\le P^-(\ell)$, $p$ prime and $\ell\ge Y$. Since $\tent\ge-1$, we obtain
\begin{equation}\label{thin}
 \sum_p \tent(p)\le \negli(D)+
 \#\{r\in[X-2D,X+2D]: y<P^-(r)<Y\}.
\end{equation}
Only negative weights can increase the sum when removed, and each costs at most one. A bound by $|\tent|\ll L$ here would lose a logarithm.

\section{The exceptional range and the linear estimate}\label{linear}
\subsection*{Counting exceptional composites}
For $P^-(r)=p\in(y,Y)$ split $p$ into dyadic ranges $[M,2M)$. Apply Lemma~\ref{rough} with $z=\lfloor X^{1/20}\rfloor$ to the primes $p$, then to $r/p$ for each such $p$. Their interval lengths are $\asymp M$ and $\asymp D/M$, both $\gg X^{1/4}$ by \eqref{range}, and $P^-(r/p)\ge p$. This costs $O(D/L^2)$ per range. There are $O(n)$ ranges, proving the bound required in \eqref{thin}.

\subsection*{Multiples in a triangular average}
For \eqref{typeI} we use the decay of the Fourier coefficients of the triangular kernel. Write
$K_h(\xi)=h^{-2}|\sum_{0\le j<h}e(j\xi)|^2$.
Fourier expansion of $\ind_{d\mid r}$ turns the inner sum into
\[
   \frac1d\sum_{a=0}^{d-1} K_h(a/d)\sum_t f(t)e(at/d).
\]
The zero mode contributes $\negli(D)$ by \eqref{plain}. At a reduced frequency $\xi=b/q\in(0,1)$ only multiples of $q$ occur. Writing $\dist{\xi}$ for distance to the nearest integer, we obtain by geometric summation
\[
 c_\xi=K_h(\xi)\sum_{1\le j<Y/q}\frac{a_{jq}}{jq},\qquad
 |c_\xi|\ll (L/q)\min(1,(h\dist{\xi})^{-2}).
\]
Consequently
\[
 \sum_\xi |c_\xi|^2
   \ll L^2\sum_{2\le q\le Y} q^{-2}
            \sum_{j\ge1}\min\big(1,(q/(hj))^4\big)
   \ll L^3/h.
\]
The inner sum is $O((q/h)^4)$ for $q\le h$ and $O(q/h)$ for $q>h$, by splitting at $j=q/h$ in the second case. Distinct frequencies are separated modulo one by $Y^{-2}$. Expanding the square and bounding geometric sums gives
\[
 \sum_{t\in I\cap\Z}\Big|\sum_\xi c_\xi e(t\xi)\Big|^2
   \ll (D+Y^2 L)\sum_\xi |c_\xi|^2 .
\]
Indeed the off-diagonal row sum is $\ll\sum_{j\le Y^2}Y^2/j$ by spacing. Cauchy--Schwarz against $f$ proves \eqref{typeI}, since $\sum |f|^2\ll DL^2$ and $(1+Y^2L/D)/h=1/h+Y^2L/X\ll X^{-1/4}$ uniformly by \eqref{range}.

\section{From a parabola to a logarithm}\label{phases}
Why do quadratic phases enter \eqref{typeII}? As we shall see in \eqref{strips}, the exceptional frequencies of $\tent(x)\tent(x+s)$ lie near $\alpha s/X$ for rationals $\alpha$ of small denominator. For each $\alpha$, one quadratic phase accounts for all shifts $s$, since
\[
  \alpha\frac{(x+s)^2-x^2}{2X}=\frac{\alpha s}{X}x+\frac{\alpha s^2}{2X}.
\]
We therefore seek cancellation against every linear twist of this phase. For each fixed $C>0$ and rational $\alpha=a/q$ with $|a|,q\le L^C$, $q\ge1$, we claim
\begin{equation}\label{chirp}
 \sup_{\theta\in\R}\left|\int_{\R}\tent(x)e\left(-\frac{\alpha x^2}{2X}+\theta x\right)\dd x\right|
   =\negli(D).
\end{equation}
To see why a logarithm helps, first take $\theta=\alpha$ and write $x=X+u$. The phase in \eqref{chirp} is a constant minus $\alpha u^2/(2X)$. Even for $\alpha=1$ the exponential has variation of order $D^2/X$ on $I$. Partial summation using the ordinary prime estimate \eqref{plain} would thus cost $\sqrt X L^4 D^2/X$, larger than $D$. We can remove the quadratic term before partial summation. For $|u|\le 2D$, Taylor expansion gives
\[
 \alpha X\log(X+u)-\alpha(X+u)
 =\alpha X(\log X-1)-\frac{\alpha u^2}{2X}
   +O\left(\frac{|\alpha|D^3}{X^2}\right).
\]
The linear correction cancels the first-order term and gives a periodic factor on the integers. The cubic error is small since $D^3/X^2=X/h^3=1/G$. We now allow $\theta$ to vary and account for the shifts in the triangular average.

\subsection*{Two inputs from Dirichlet nonvanishing}
The prime sum estimates in \cite{prime,formalization}, with the Dirichlet nonvanishing theorem of \cite{grh,community}, give for $u\asymp X$, intervals $J\subset I$, $1\le q\le L^C$, $a\in\Z$ and $|t|\le X^2$
\begin{align}
 \sum_{p\le u}\log p &=u+O(\sqrt X\,L^4),\label{plain}\\
 \left|\sum_{p\in J}\log p\, e(t\log p-ap/q)\right|
 &\ll q\left(\frac{X}{1+|t|}+\sqrt X\,L^4\right).\label{twist}
\end{align}
For \eqref{plain} use \texttt{ordinary} in \texttt{Erdos470Character.lean}, rounding $u$ down at a cost of at most one in the main term. For \eqref{twist}, all primes in $I$ exceed $q$. On the units modulo $q$ we can therefore expand $e(-ap/q)$ in at most $q$ Dirichlet characters, each coefficient having modulus at most one.

Subtract two prefix estimates from \texttt{norm\_log\_prime\_sum} of \cite{prime} at frequency $2\pi t$. Since the endpoints are at most $2X$ and $\log(4q(1+2\pi|t|)(2X+6))\ll_C L$, the error per character is $O_C(\sqrt X\,L^4)$. Only the principal character contributes the additional term $O(X/(1+|t|))$.

\subsection*{Only the nearly stationary frequencies matter}
For the given $C$ and a desired saving $L^{-J_0}$ choose $P_0>J_0+C+10$. If $|\theta-\alpha|>L^{P_0}/h$, the derivative of the phase on the support has modulus $\gg |\theta-\alpha|$ and is monotone. The total variation of $\tent$ is $O(DL/h)$ by \eqref{smooth}. Integration by parts thus gives $O(DL^{1-P_0})$.
Otherwise, inserting the triangular kernel and setting $v=x-r$ gives an average, with weight $(h-|v|)_+/h^2$, of the sums
\[
 \sum_{r\in I\cap\Z}(\lambda(r)-1)e(\phi(r)),\qquad
 \phi(r)=-\alpha(r+v)^2/(2X)+\theta(r+v),\quad |v|\le h .
\]
Put $t=\theta X$. In this range $|t|\le 2XL^C<X^2$ for large $k$, as required in \eqref{twist}. The difference $\psi(r)=\phi(r)-(t\log r-\alpha r)$ satisfies
\[
 \psi'(r)=(\theta-\alpha)\frac{r-X}{r}
       -\alpha\frac{(r-X)^2}{Xr}-\frac{\alpha v}{X}.
\]
With the correction $-\alpha r$ the derivatives of the two phases differ by just $-\alpha v/X$ at $r=X$. Uniformly for $|v|\le h$ we obtain
\[
 \int_I|\psi'|
 \ll \frac{L^{P_0}D^2}{hX}+\frac{L^C D^3}{X^2}+\frac{L^C hD}{X}
 =\frac{L^{P_0}+L^C}{G}+L^C\ll L^{P_0}.
\]
Thus partial summation against $e(\psi(r))$ costs at most a factor $O(L^{P_0})$ in the bound for any partial sum in \eqref{twist}.

If $\alpha\ne0$, then $|\alpha|\ge L^{-C}$ and hence $|t|\gg X/L^C$. By \eqref{twist} and partial summation the prime part is $O(\sqrt X\,L^{P_0+2C+5})=\negli(D)$. For the unweighted part expand the square by differences $b$. For $1\le b\le 2D$ the linear frequency $-\alpha b/X$ has modulus between $L^{-C}/X$ and $2L^C/h<1/2$. Hence
\[
 \left|\sum_{r\in I\cap\Z}e(\phi(r))\right|^2\ll D+\sum_{1\le b\le 2D}\frac{X}{|\alpha|b}\ll X L^{C+1}.
\]
The square root is again $\negli(D)$.

\subsection*{Zero curvature}
For $\alpha=0$ we use $q=1$. If $|\theta|\le L^{3P_0}/D$, partial summation directly against $\lambda-1$ and \eqref{plain} give $O((1+L^{3P_0})\sqrt X\,L^4)$. Otherwise \eqref{twist} and the same variation estimate give
\[
 \ll L^{P_0}\big(D/L^{3P_0}+\sqrt X L^4\big)
\]
for the prime part, and a geometric sum gives $O(D/L^{3P_0})$ for the unweighted part since $|\theta|\le L^{P_0}/h$. This completes \eqref{chirp}.

\section{From arbitrary coefficients to rectangles}\label{rect}
The bilinear estimate \eqref{typeII} tests $\tent(m\ell)$ against arbitrary functions of \emph{each} factor, whereas \eqref{chirp} describes $\tent$ as a function of one variable. As in \cite[\S 6, (8)]{grp}, two applications of Cauchy--Schwarz remove the coefficients and leave a sum over rectangles.

At least one factor is at most $\sqrt{2X}$. Split there, putting the smaller-range variable first and restricting the other coefficient as needed to avoid double counting. After $O(L)$ dyadic subdivisions it suffices to show
\[
 T_M=\sum_{M\le m<2M}\sum_{\ell\in\Z} a_m b_\ell \tent(m\ell)=\negli(D),
 \qquad Y\le M\le\sqrt{2X}.
\]
We extend the coefficients by zero, and take $M$ a power of two. Put
\[
          A=M/h,\qquad B=D/M,\qquad AB=D/h .
\]
Here $A$ is integral, $A\le 2B$ and both $A$ and $B$ exceed every fixed power of $L$. A row has $O(B)$ possible columns. Within a block of $A$ consecutive rows, the centre $X/m$ moves only $O(B)$, so an entire block also uses only $O(B)$ columns.

Apply Cauchy--Schwarz over this entire set of columns for a block $\mathcal B$, including columns with $b_\ell=0$. This eliminates $b_\ell$ and leaves the full inner products of rows. Expanding, then applying Cauchy--Schwarz to the $A^2$ pairs of rows, gives
\[
 |T_{\mathcal B}|^4\ll B^2 A^2
  \sum_{m,m'\in\mathcal B}
    \left(\sum_\ell \tent(m\ell)\tent(m'\ell)\right)^2 .
\]
H\"older over the $h$ blocks costs $h^3$. By nonnegativity we can include all pairs $m,m+d$ in $[M,2M)$ with $0\le d<A$, at a cost of at most a factor two for ordering. As $h^3 B^2 A^2(MAB^2)=D^4$, it suffices to prove
\begin{equation}\label{recttarget}
 \sum_{0\le d<A}\sum_{M\le m<2M-d}
       \left(\sum_\ell \tent(m\ell)\tent((m+d)\ell)\right)^2=\negli(MAB^2).
\end{equation}
Expanding this square produces four products from rows $m,m+d$ and columns $\ell,\ell+b$, with $|b|\le4B$. In particular, we must keep the signs when summing over $b$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node at (-1.87,1.14) {$m+d$};
\node at (-1.87,0) {$m$};
\node at (0,-.56) {$\ell$};
\node at (4.6,-.56) {$\ell+b$};
\draw (0,0)--(4.6,0)--(4.6,1.14)--(0,1.14)--cycle;
\foreach \x/\y/\val in {0/0/{m\ell},4.6/0/{m\ell+bm},0/1.14/{m\ell+d\ell},4.6/1.14/{m\ell+d\ell+bm+db}}{
\node[fill=white,inner sep=3pt] at (\x,\y) {$\val$};}
\end{tikzpicture}
\caption{The two horizontal increments differ by $db$. Its size is at most $4AB$, much smaller than $h$.}
\label{fig:rectangle}
\end{figure}

The four entries in Figure~\ref{fig:rectangle} are the arguments of $\tent$. The small discrepancy $db$ lets us treat them as translates by two independent shifts. We must still average over both shifts to obtain cancellation.

\section{From the product grid to an integral}\label{quad}
Replace the two displacements $d\ell$ and $d(\ell+b)$ by $s=dX/m$. Put
\[
 H_m(x)=\tent(x)\tent(x+s)\tent(x+bm)\tent(x+s+bm).
\]
On the support of $\tent(m\ell)$ we have $\ell=X/m+O(B)$, so both shifts change by $O(AB)$. In units of the smoothing length the error is $O(AB/h)=O(1/G)$. By \eqref{smooth}, replacing each rectangle by $H_m(m\ell)$ costs $O(L^4/G)$ per term. The common factor $\tent(m\ell)$ leaves only $O(MB)=O(D)$ terms for each $(d,b)$. Summed over the $O(AB)$ shift pairs, the error is $O(DAB L^4/G)=\negli(DAB)$, as required in \eqref{recttarget}.

\begin{lemma}[Sampling lemma]\label{sampling-lemma}
Uniformly in $0\le d<A$, $|b|\le4B$,
\begin{equation}\label{sampling}
 \sum_{M\le m<2M-d}\sum_{\ell\in\Z} H_m(m\ell)
 =\int_M^{2M-d}\int_{\R}H_m(x)\dd x\,\frac{\mathrm dm}{m}+\negli(D).
\end{equation}
\end{lemma}

\begin{proof}
In one row the spacing $m\ge 2^n h$ is much larger than the smoothing length. A single row might therefore miss most of the mass. As in \cite[\S 7, (9)]{grp}, we average over nearby rows. Increasing $m$ by one near a row $v$ shifts a typical product by about $X/v$, or $X/v^2$ lattice spacings. If this ratio is close to a rational with small denominator, the rows can keep sampling the same few positions. We show that few blocks have this defect.

\subsection*{Freezing a block of rows}
For $m,v\in[M,2M]$ we have
\[
 |H_m(x)-H_v(x')|\ll (L^4/h)\big(|x-x'|+B|m-v|\big),
\]
since $|b|\le4B$ and $dX/M^2\le B$. For a desired error $O(DL^{-J})$, fix an integer $R>J+6$ and split the rows into blocks of length $U=\lceil A L^{4R}\rceil$. A final incomplete block costs $O(UB L^4)=\negli(D)$ on either side. For a full block starting at $v$ put
\[
 F_v(t)=\sum_{\ell\in\Z} H_v\big(v(\ell+t)\big),\qquad \beta_v=X/v^2 .
\]
At most $O(B)$ terms contribute at any point, so this $1$-periodic function has supremum $\ll B L^4$ and Lipschitz constant $\ll BvL^4/h\ll AB L^4$. Its mean is exactly the integral we seek for row $v$,
\[
 \int_0^1 F_v(t)\dd t=\frac1v\int_{\R}H_v(x)\dd x .
\]
We replace row $m=v+j$ by $F_v(j\beta_v)$. Indeed,
\[
 |(v+j)\ell-v(\ell+j\beta_v)|=j|\ell-X/v|
       \ll U(B+UX/M^2)
\]
whenever either summand is nonzero. There are $O(B)$ indices in the union of the two supports for each row. The total replacement error divided by $D$ is
\[
  \ll L^4\left(\frac{UB}{h}+\frac{U^2X}{M^2h}\right)
  \ll L^{4+8R}/G .
\]
In the integral the same normalization gives an error $\ll L^4(UB/h+U/M)$ on replacing $H_m/m$ by $H_v/v$. Both functions vanish outside an interval of length $O(D)$. It remains to compare the average of $F_v(j\beta_v)$ over $0\le j<U$ with the mean of $F_v$.

\subsection*{Why exceptional rotations are rare}
Approximate $F_v$ by its Fej\'er mean of order $Q=\lceil A L^R\rceil$. The normalized kernel satisfies
\[
  \frac1Q\left|\sum_{j=0}^{Q-1}e(jt)\right|^2
  \ll\min\left(Q,\frac{1}{Q\dist{t}^2}\right),
\]
and integration against the Lipschitz bound gives a uniform error $\ll AB L^4\frac{\log(2Q)}{Q}$. The nonconstant coefficients of the approximation are $\ll B L^4$. By summing a geometric progression, the error of the orbit average from the mean, divided by $B$, is at most a constant times
\begin{equation}\label{orbit}
 L^4\left(\frac{A\log(2Q)}{Q}+
   \sum_{r=1}^Q\min\left(1,\frac{1}{U\dist{rX/v^2}}\right)\right).
\end{equation}
A zero denominator here and below gives the full trivial bound.

For fixed $r\ge1$ put $T=rX/M^2\ge1/2$. As $v$ runs over full block starts, $rX/v^2$ decreases through $[T/4,T]$ in steps $\gg TU/M$. Only $O(T)$ integer neighbourhoods of radius $\delta\le1/2$ meet this interval, each containing $O(1+\delta M/(TU))$ samples. Hence
\[
 \frac{U}{M}\#\{v:\dist{rX/v^2}\le\delta\}
      \ll rXU/M^3+\delta .
\]
Count distances at most $1/U$ first, including zero, then group the rest by dyadic upper bounds $\delta$ up to $1/2$. The weight in \eqref{orbit} is $O(1/(U\delta))$ on each group. The first term above sums geometrically and the second costs $O(1/U)$ per group. Summing also over $r$ gives
\[
 \frac{U}{M}\sum_v\sum_{r=1}^Q\min\left(1,\frac{1}{U\dist{rX/v^2}}\right)
 \ll\frac{Q\log(2U)}{U}+\frac{Q^2XU}{M^3}
 \ll L^{1-3R}+\frac{L^{6R}}{G}.
\]
Including the Fej\'er error in \eqref{orbit} and the errors from freezing gives a total error in \eqref{sampling} of $O(D(L^{5-R}+L^{4+8R}/G))$. This is $O(DL^{-J})$ by the choice of $R$ and the growth of $G$.
\end{proof}

\section{Why quadratic phases appear}\label{finish}
We now sum \eqref{sampling} over the $O(AB)$ shift pairs $(d,b)$. The errors total $\negli(DAB)$ with $DAB=MAB^2$. The terms with $d=0$ cost $O(DBL^4)$, negligible since $A\ge 2^n$. For $d>0$ change variables from $m$ to $s=dX/m$ and put
\[
 g_s(x)=\tent(x)\tent(x+s),\qquad
 \widehat g_s(\xi)=\int_{\R}g_s(x)e(\xi x)\dd x .
\]
The remaining integral for given $d,b$ equals
\begin{equation}\label{spectral}
 \int_{dX/(2M-d)}^{dX/M}
 \int_{\R}|\widehat g_s(\xi)|^2\,e(bdX\xi/s)\dd\xi\,\frac{\mathrm ds}{s}.
\end{equation}
This is the Fourier formula for the autocorrelation at $bm=bdX/s$. At fixed $s$ the weight $|\widehat g_s(\xi)|^2$ is independent of $b,d$, so we can sum the phases first. Indeed $\int \mathrm ds/s\le\log 2$ for each $d$ and $\int|\widehat g_s|^2\ll DL^4$ by Plancherel. At fixed $s$, the endpoints in \eqref{spectral} impose precisely
\[
 \frac{Ms}{X}\le d\le\frac{2Ms}{X+s}
\]
in addition to $1\le d<A$. This restriction is independent of $b$. We thus need cancellation in sums of the form
\[
              \sum_{d}\sum_{|b|\le4B} e(bd\beta),\qquad \beta=X\xi/s .
\]

\subsection*{When can many rows resonate?}
For a target $O(DAB L^{-J})$ in \eqref{recttarget} take $P=J+11$ and $K=L^{4P}$. By the two integral bounds above we may discard $d<A/L^P$ at cost $O(DAB L^{4-P})$. Hence $D/(2L^P)\le s\le D$. The compactly supported Lipschitz function $g_s$ has almost everywhere derivative $\ll L^2/h$. Applying Plancherel to this derivative gives
\[
 \int_{|\xi|>L^P/h}|\widehat g_s(\xi)|^2\dd\xi
       \ll (h/L^P)^2\int |g_s'(x)|^2\dd x\ll DL^{4-2P}
\]
by \eqref{smooth}. Thus the high frequencies cost $O(DAB L^{4-2P})$.

For the remaining $s,\xi$ we have $|\beta|\le 2L^{2P}$. Summing over $b$ costs $O(B/K)$ unless $\dist{d\beta}\le K/B$, when we use $O(B)$. If at most $A/K$ indices $d$ are exceptional, the double sum is $O(AB/K)$. Integration using the mass bound and $\int \dd s/s\le\log(2L^P)$ gives a contribution $\ll DAB L^4\log(2L^P)/K$.

If more than $A/K$ indices are exceptional, two differ by $1\le q\le 2K$, by spacing in $[0,A)$. Write $q\beta=a+\eta$ with $a\in\Z$ and $|\eta|\le2K/B$. We need an approximation finer by roughly a factor of $A$. For this we use all the exceptional indices. If $\eta\ne0$, consider one residue class modulo $q$. After subtracting the integer increment $a$ at each step, the progression advances by $\eta$ over a total length at most
\[
 A|\eta|/q\le 4K/q,
\]
since $A\le 2B$. It meets at most $4K/q+2$ integer neighbourhoods of radius $K/B$, hence at most $8K$ such neighbourhoods over all classes, counted with multiplicity. Each contains at most $1+2K/(B|\eta|)$ terms. Consequently
\[
 \frac{A}{K}<8K\left(1+\frac{2K}{B|\eta|}\right),
 \qquad |\eta|\le\frac{32K^3}{AB},
\]
where the second inequality uses $A\ge16K^2$ for large $k$. The latter bound also holds when $\eta=0$. Dividing by $q$ and multiplying by $s/X$, we obtain
\begin{equation}\label{strips}
 \left|\xi-\frac{a}{q}\frac{s}{X}\right|\ll K^3/D,\qquad
 1\le q\le2K,\quad |a|\ll K^2 ,
\end{equation}
since $s\le D$, $AB=D^2/X$ and $|\beta|\le 2L^{2P}$. Thus the exceptional frequencies lie in $O(K^3)$ strips.

\subsection*{Removing the slope}
As in \cite[\S 8]{grp}, a quadratic phase moves the centre of a strip to frequency zero for every shift $s$. Fix $\alpha=a/q$ from \eqref{strips} and write
\[
  V(x)=\tent(x)e(-\alpha x^2/(2X)).
\]
By the difference identity in \ssec{phases}, the product $V(x)\overline{V(x+s)}$ supplies frequency $\alpha s/X$ up to a constant phase. Thus
\[
 |\widehat g_s(\alpha s/X+u)|
     =\left|\int V(x)e(ux)\overline{V(x+s)}\dd x\right|.
\]
For fixed $u$, take the Fourier transform in $s$ of the integral on the right, before taking its absolute value. Substitution of $y=x+s$ gives
\[
  \widehat V(u-v)\overline{\widehat V(-v)}
\]
at frequency $v$. Fubini applies since $V$ is bounded with compact support. By Plancherel and the change $v\mapsto-v$,
\begin{align*}
 \int_{\R}|\widehat g_s(\alpha s/X+u)|^2\dd s
    &= \int_{\R}|\widehat V(v+u)|^2|\widehat V(v)|^2\dd v\\
    &\le \|\widehat V\|_\infty^2\|V\|_2^2.
\end{align*}

\subsection*{Summing the strips}
Fix the target $J$ as above. Since $K=L^{4P}$, the choice $C=8P+1$ in \eqref{chirp} covers all numerators and denominators in \eqref{strips}. In particular $\|\widehat V\|_\infty\ll D L^{-20P}$. As $\|V\|_2^2\ll DL^2$, the last integral is $O(D^3L^{2-40P})$.

In each strip write $u=\xi-\alpha s/X$. Bound $1/s$ by $2L^P/D$, then extend the integral of the nonnegative square in $s$ to the real line. The $O(K^3)$ strips, each of width $O(K^3/D)$, have total mass
\[
 \ll K^3\frac{K^3}{D}\frac{L^P}{D}\,D^3L^{2-40P}
 = D L^{2-15P}.
\]
Even the trivial bound $O(AB)$ for the shift sum now suffices. The small shifts, high frequencies and complement of the strips together cost $O(DAB L^{-J})$ since $P=J+11$. This proves \eqref{recttarget}. As $J$ was arbitrary, taking a fourth root and summing over $O(L)$ dyadic ranges proves \eqref{typeII}.

\begin{proof}[Conclusion of the proof of \eqref{variance}]
The linear and bilinear estimates \eqref{typeI}--\eqref{typeII}, together with \eqref{thin} and the count in \ssec{linear}, give \eqref{upper}. Multiplying by $L$ bounds the left side of \eqref{testid} by $O(nD/L)$. Restrict to full windows and divide by $|\mathcal W|=2D-h+1\sim 2D$. The comparison in \ssec{test} gives \eqref{variance}, since $L\asymp k$ and $h^{-2}=o(1/k)$. This proves Theorem~\ref{local-ms} and Lemma~\ref{prime-window}.
\end{proof}

\Needspace{10\baselineskip}
\part*{Notes on the proofs}
\section{Related arguments and analytic inputs}\label{related}
\subsection*{Two-prime constructions}
Melfi \cite[p.~509]{M} deduces infinitude if $p_{i+1}-p_i<\sqrt{p_i}/10$ for all large $i$ and discusses work of Kravitz and Pajunen. Under the Riemann hypothesis (RH), Amato, Hasler, Melfi and Parton \cite[Theorem~1]{AHMP} construct primitive weird numbers with $r$ distinct prime factors for each $r\ge3$, fixing the exponent of two at $13$.

Pickett \cite{grp} and \texttt{Hiphex} \cite{hip} allow any sufficiently large base $m$ with $\sigma(m)=2m-1$. The Lean reduction in \cite{grp} assumes a prime-pair assertion. For $m=2^k$, \texttt{Hiphex} \cite{hipclusters} obtains the count in \eqref{above} with $N\in\mathcal A_k$ with $X_k^{7/9}\le X_k-N\le X_k^{7/9+\varepsilon}$. Taking $\varepsilon/2$ handles the open left endpoint. Subdivision (\ssec{deductions}) gives the lower bound in \eqref{maxprofile}.

\subsection*{The length of the prime windows}
Pickett \cite{grp} uses the short-interval uniformity theorem of Matom\"aki, Shao, Tao and Ter\"av\"ainen \cite{MSTT}. The proof in \cite{hip} is elementary. Both \cite[\S 2]{grp} and \cite[\S 1]{hip} bound prime counts from below in most windows of length $\asymp X^{1/3+\delta}$, uniformly over fixed ranges of $\delta$ bounded away from zero. In Theorem~\ref{local-ms}, writing $k=3t+r$ with $0\le r\le2$ gives
\[
 h=X^{1/3+\delta_k},\qquad \delta_k=\frac{n_0-(r+2)/3}{k+2}\longrightarrow0 .
\]
The mean square controls errors of both signs even as $\delta_k\to0$. Section~\ref{phases} handles quadratic phases by twisting prime sums. Sampling in \ssec{quad} works because $X/h^3$ decays faster than any fixed negative power of $\log X$.

Under $H(\eta)$ (RH and a pair-correlation bound), Languasco, Perelli and Zaccagnini \cite[Theorem~1]{LPZ} bound the localized Selberg integral of $|\psi(u+h)-\psi(u)-h|^2$ over $[X,X+Y]$ by $O_\varepsilon(hYX^\varepsilon)$ for $0<\eta<1$, $1\le h\le X^{1-\eta}$ and $hX^\eta\le Y\le X$. Here $\psi(u)=\sum_{p^a\le u,\,a\ge1}\log p$. Their range includes $Y=X/h$ with $h$ as in \eqref{scale} and $\eta=1/4$. We use \eqref{plain} and \eqref{twist} without a pair-correlation assumption.

\section*{Formal verification}\label{formal}
The accompanying Lean formalization \cite{formalization} proves Theorems~\ref{main}--\ref{profile} and Corollary~\ref{gaps}. It expresses the results as twelve statements, including Erd\H os 470(ii) and both of Melfi's conjectures. An earlier version \cite{source}, dated 21 December 2026, established existence for every sufficiently large exponent and hence Erd\H os 470(ii) and Melfi's first conjecture.

For \eqref{plain}--\eqref{twist}, Lean uses nonvanishing of Dirichlet $L$-functions for $\Re s>1/2$, excluding $s=1$ for the principal character. The proof comes from the community edition \cite{community} of the formalization by Alp\"oge with Claude \cite{grh}. The final statements have no prime-gap or nonvanishing premise. The bounds \eqref{edge} and \eqref{latticebound} are independent of this input.

Lean's kernel, \texttt{con-ron} and NanoDa each accepted the complete export, including the proof of nonvanishing. The independent kernel \texttt{con-ron} also checked that all twelve results match the statements formulated separately using only Mathlib.

\subsection*{How the proofs differ}
Lean proves Theorem~\ref{local-ms} for the same $2D-h+1$ starts and ordinary prime counts. The stronger rate \eqref{variance} is proved here only. For the left side of \eqref{testid} divided by $D$, Lean gives $100000044/n^7$ on $3n^{10}\le k\le6n^{10}$. Taking $n=n_0$ puts $k$ in this range eventually, giving the limit by the comparison in \ssec{test}.

For Lemma~\ref{prime-window} the fixed bound $2^{-30}$ holds for all large $n$ whenever
\[
              3\cdot2^{64}n\le k\le\max(6\cdot2^{64}n,6n^{10}).
\]
This covers $\delta k/2\le n\le\delta k$ for every fixed $0<\delta\le1/(3\cdot2^{64})$ once $k$ is large. In a poor window the sum of $\log p$ is at most $h\log(2X)/(2\log X)\le2h/3$. Each such window contributes at least $1/9$ to \eqref{testid}, so there are at most $9\cdot2^{-30}D<cD/4$ poor starts.

Lean uses different constants in the construction and finite Fourier sums in the analytic argument. For the global upper bound it uses a progression sieve for long runs and rotations for short runs. The continuous argument in Part~\ref{analytic-part} and the alternative derivation in \ssec{global}, including Lemma~\ref{curve}, lie outside the formal checks.

\Needspace{10\baselineskip}
\section*{Acknowledgements}
The formal statement draws on \href{https://github.com/google-deepmind/formal-conjectures/blob/9097e2f90e66d2f6244209cb1c07f7120d17ec53/FormalConjectures/ErdosProblems/470.lean}{Google DeepMind's Formal Conjectures}. Earlier reductions and divisor arguments came from contributors to \href{https://lefttosolve.com}{Left to Solve}, particularly \texttt{hyprspacecoyote}, \texttt{ivillar} and \texttt{biondadave}. The formalization uses Lean and Mathlib. The discussion of exposition by Bloom and van Doorn \cite[\S 6]{BV} informed the organization of this paper.

\subsection*{Use of AI}
The author initiated the project, selected the problem, directed the research, identified relevant developments, challenged intermediate results and oversaw the work through completion. OpenAI's ChatGPT and Codex developed the mathematical arguments, wrote the Lean proofs and generated the manuscript under the author's direction. Anthropic's Claude prepared the Palomar submission files and contributed to verification of the formalization. The manuscript has not undergone independent human review.

\end{document}